\documentclass[11pt,letterpaper]{article}
\usepackage[letterpaper,textwidth=6.34in,textheight=9.23in,top=.865in,footskip=28pt]{geometry}
\usepackage[T1]{fontenc}
\usepackage{amsmath,amsthm}
\usepackage{newtxtext,newtxmath}
\usepackage{microtype,enumitem,booktabs,xcolor}
\definecolor{cross}{RGB}{21,83,167}
\definecolor{source}{RGB}{0,108,78}
\definecolor{web}{RGB}{116,46,149}
\usepackage[colorlinks,linkcolor=cross,citecolor=source,urlcolor=web,
 breaklinks=true,pdfauthor={twinheterodox},
 pdftitle={Sparse binary digits and rare repetitions in Mersenne subsums},
 pdfsubject={Binary expansions, repeated terms and differences of reciprocal Mersenne sums}]{hyperref}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{proposition}[theorem]{Proposition}
\newcommand{\N}{\mathbb N}
\newcommand{\Z}{\mathbb Z}

\newcommand{\E}{\mathbb E}
\newcommand{\Prob}{\mathbb P}
\newcommand{\ind}{\mathbf 1}
\newcommand{\eps}{\varepsilon}

\newcommand{\dist}{\operatorname{dist}}

\newcommand{\pr}{\mathcal P}
\begin{document}
\begin{center}
{\fontsize{15.5}{20}\selectfont\bfseries Sparse binary digits and rare repetitions in Mersenne subsums\par}
\vspace{9pt}
{\large twinheterodox\par}
{\small Prepared with Codex\par}
\end{center}
\begin{abstract}
We prove that after any finite sequence of decisions to take or omit
the terms \(1/(2^n-1)\), there are continuum many ways to continue
so that the sum is a Liouville number with only \(O(\log\log X)\)
ones in its first \(X\) binary places. We can confine all sufficiently
late ones to primes, to squares, or to a fixed list with only
\(O((\log X)^2)\) entries through \(X\). The reciprocals of the selected
exponents nevertheless have divergent sum.

We also prove that every sufficiently small positive real number is
an infinite sum of terms \(1/(2^n-1)\) if we allow a second copy at
indices on the same fixed list. We can space consecutive repeats
\(i,i'\) so that \(i'>i^{1+\delta}\) for an absolute \(\delta>0\).
Each target then uses only \(O(\log\log X)\) repeats through \(X\).
Under this spacing rule, however, any common list must offer at
least \(c(\log X)^2\) positions through \(X\) for some \(c>0\),
even to cover just the sufficiently small positive dyadic rationals.

Finally, let \(W\) be the sum of the full series. For every rational
\(0<x<W\) with even reduced denominator we construct two disjoint
infinite subsums that are both Liouville numbers and differ by \(x\).
\end{abstract}

\section{What can the binary digits of a subsum look like?}

Start with
\[
          \frac13=0.01010101\ldots\quad\text{in base two}.
\]
There is a one at every even position. Can we add infinitely many
distinct terms from
\[
                \frac17,\quad\frac1{15},\quad\frac1{31},\quad
                \frac1{63},\quad\ldots
\]
so that eventually \emph{every} one in the answer occurs at a prime
position? Each term we add writes another periodic string of ones
before we carry, since
\((2^n-1)^{-1}=2^{-n}+2^{-2n}+2^{-3n}+\cdots\). Somehow the
carries must clear every sufficiently late even position.

We can do this and use very few of the prime positions. We can even
insist on squares instead. In either case the sparsity is a property
of the sum after carrying. In fact the reciprocals of the
selected \emph{exponents} must have divergent sum.

Write \(\N=\{1,2,\ldots\}\) and put
\[
 w_n=\frac1{2^n-1},\qquad S(A)=\sum_{n\in A}w_n,\qquad
 K=\{S(A):A\subseteq\N\},\qquad R_h=\sum_{n>h}w_n,\qquad W=R_0 .
\]
Erd\H{o}s \cite[p.~105]{E} asked whether \(S(A)\) is irrational for
every infinite \(A\). This is problem~257 in Bloom's list \cite{Bloom}.
Every nonnegative rational has an eventually periodic binary expansion.
Here we ask how close an infinite subsum can come to the simplest
possible behavior, an expansion that is eventually zero.

Throughout, \(\log\) is natural, \(U\gg_A V\) means \(U\ge c_A V\)
for some \(c_A>0\), and we use
\[
     \delta=\frac1{512000}.
\]
Choose a list \(L\) in advance. It can be the primes, the perfect
\(b\)-th powers for any fixed integer \(b\ge1\), or
\begin{equation}\label{eq:list}
     L_*=\{\lfloor \exp(\sqrt{j})\rfloor:j\ge1\}.
\end{equation}
The last list has \((\log X)^2+O(1)\) elements through \(X\), since
consecutive unrounded entries eventually differ by more than one.

\begin{theorem}\label{thm:ordinary}
Prescribe arbitrarily which of \(1,\ldots,h\) belong to \(A\).
There are continuum many infinite extensions \(A\) for which \(S(A)\)
is a Liouville number and the successive positions \(k_i\) of the ones
after its binary point eventually satisfy
\begin{equation}\label{eq:gaps}
      k_i\in L,\qquad k_{i+1}>1.05k_i,\qquad k_{i+2}>k_i^{1+\delta}.
\end{equation}
In particular there are only \(O(1+\log\log X)\) ones through place
\(X\ge3\).
\end{theorem}

A Liouville number is an irrational real number admitting rational
approximations \(p/q\), \(q>1\), of error less than \(q^{-m}\) for
every positive integer \(m\). It is automatically transcendental.
Fast growth of the selected exponents easily gives Liouville numbers
by truncating the \emph{sum}. Achieving the same by truncating its
\emph{binary expansion} places a very different demand on the exponents.

For a rational number, shifting the binary expansion by the length
of its period changes only finitely many digits. In
Theorem~\ref{thm:ordinary} a shift by one changes very few digits,
since a change needs a one at one of the two positions. Both
situations force a lower bound on the size of the selection.

\begin{proposition}\label{prop:mass}
Let \(A\) be infinite and write \(\xi_i\) for the \(i\)-th digit of
\(S(A)\) after the binary point. Suppose that for some fixed integer
\(\ell\ge1\) and some \(\kappa>0\),
\[
          \#\{1\le i\le X:\xi_i\ne\xi_{i+\ell}\}
                =O\bigl(X/(\log X)^\kappa\bigr).
\]
Then for every sufficiently large \(X\),
\begin{equation}\label{eq:mass}
              \sum_{\substack{a\in A\\a\le X}}\frac1a
               \gg_A \frac{\log\log X}{\log\log\log X}.
\end{equation}
In particular this holds for every extension in
Theorem~\ref{thm:ordinary}.
\end{proposition}

We deduce the proposition in Section~\ref{sec:mass} from the proof
of our reciprocal mass bound for rational sums \cite{Mass}. In the
setting of Theorem~\ref{thm:ordinary}, divergence alone also follows
from Ringer's obstruction to very close dyadic approximations
\cite[Proposition~9.5(i)]{Ringer}.

\subsection{Prescribing the value}

Suppose instead that we want the sum to be exactly \(1/2\). Allow
the terms \(1/3,1/7,1/15,\ldots\) once each, with an occasional
second copy. How many opportunities to repeat a term do we need to
allow, and how many do we actually have to use?

\begin{theorem}\label{thm:repeat}
For every real \(0<x<2W\) there is a representation
\begin{equation}\label{eq:rep}
               x=\sum_{n\ge1} c_n w_n,\qquad
               c_n\in\{0,1,2\},
\end{equation}
with infinitely many nonzero coefficients. Beyond an initial segment,
the successive indices \(i,i'\) with coefficient two belong to \(L\)
and satisfy \(i'>i^{1+\delta}\). For \(0<x\le R_1\) the initial segment
can be chosen independently of \(x\). For all sufficiently small
positive \(x\) the restrictions hold from the first repeat.
\end{theorem}

In particular \(R_1>1/2\), already by adding \(w_2,w_3,w_4\).
With the list \(L_*\), each sufficiently small target uses only
\(O(1+\log\log X)\) of the roughly \(\log^2 X\) opportunities through
\(X\). A common list really does need this many entries.

\begin{theorem}\label{thm:sharp}
Let \(\eta>0\). Suppose that every sufficiently small positive
dyadic rational has a representation \eqref{eq:rep} in which, above
a fixed threshold, the repeats belong to a set \(E\) and consecutive
repeats satisfy \(i'>i^{1+\eta}\). Even allowing finite sums, we have
\[
 \#(E\cap(n,2n])\ge\eta\log_2 n-1-o(1),\qquad
 \#(E\cap[1,X])\ge\frac{\eta}{2}(\log_2 X)^2-O_\eta(\log X).
\]
\end{theorem}

The condition concerns all small dyadic rationals, including those
with large numerators. It would be interesting to know the cost for
the single sequence \(2^{-m}\).

\subsection{Differences of two ordinary subsums}

Apply Theorem~\ref{thm:repeat} to \(W-x\) and replace each \(c_n\)
by \(1-c_n\). For \(0<x<W\) this writes \(x=S(A)-S(B)\) with
\(A,B\) disjoint and the same eventual restrictions on \(B\) as on
the repeats. The proof allows \(B\) to be finite or empty. At
\(x=1/2\), finiteness would already give a counterexample to the
conjectured irrationality, since finite sums have odd denominator.

We can insist on infinitely many terms on both sides if we slightly
relax the spacing. For example, we can write
\[
       \frac12=\left(\frac13+\frac17+\cdots\right)
                     -\left(\frac1{2^{b_1}-1}+\frac1{2^{b_2}-1}+\cdots\right)
\]
with disjoint infinite selections, both sums Liouville and the
subtracted exponents growing faster than any geometric progression.
Here the two displayed positive terms can indeed be kept, as we
verify in Section~\ref{sec:signed}.

\begin{theorem}\label{thm:signed}
Let \(0<x<W\) be rational with even reduced denominator. There are
continuum many pairs of disjoint infinite sets \(A,B\) satisfying
\(S(A)-S(B)=x\) for which both sums are Liouville numbers. Writing
\(B=\{b_1<b_2<\cdots\}\), we can require
\[
             b_{j+2}>b_j^{1+\delta}\quad\text{eventually}.
\]
Given any \(F\subseteq\N\) with \(\sum_{f\in F}1/f<\infty\), we can
also require \(B\cap F\) finite. The set \(A\) satisfies \eqref{eq:mass}.
\end{theorem}

Why restrict the denominator? Consider \(x=1\). Since \(R_1<1\),
the positive sum must contain \(w_1=1\). The two remaining tails
must be equal. The uniqueness of ordinary selections proved in
Section~\ref{sec:trials} makes their index sets identical, and
disjointness makes both empty. An even reduced denominator rules
out stopping at any finite signed sum, since each \(2^n-1\) is odd.

Erd\H{o}s \cite{EL} proved that every real number is a sum of two
Liouville numbers. For a rational difference alone, one can simply
translate a Liouville number by the given rational. Here both numbers
must come from the same prescribed series, and they cannot share
even one summand.

\subsection{How one change can last a long time}\label{sec:method}

If \(w_n\) were \(2^{-n}\), the entire tail after \(n\) would exactly
match the \(n\)-th term. In our series the tail falls short by about
\((2/3)4^{-n}\). A target in the resulting gap can be too large to
reach if we omit the term and too small if we take it. This is the
only way the ordinary expansion can fail.

We try many ways of leaving the gap. For Theorem~\ref{thm:ordinary}
we start from a dyadic target and add a single binary digit far out.
For Theorem~\ref{thm:repeat} we keep the target fixed and use one term
twice. In either case we want to choose the position so that the next
failure comes much later. The key observation is that a failure gives
a finite sum \emph{extremely close} to the target. If many trials all
failed, we could compare these sums at a binary place beyond their
last chosen terms but still within their accuracy.

One comparison explains the size of the gain. Three trials leave
long intervals on which their choices differ. At a carefully chosen
later binary place we make these differences contribute
\(0,5/16,10/16\), respectively, up to reversing the order.
Everything we cannot control fits in an interval of length less than
\(0.61\). On the circle the three numbers need an arc of length at
least \(10/16=0.625\). Thus the three readings cannot agree even
modulo one. Two readings would give no such contradiction.

\paragraph{Antecedents.}
The comparison of a term with its tail goes back to Kakeya
\cite[p.~251]{Kakeya}. For these reciprocals see Cook
\cite[Theorems~1.8 and~1.11]{Cook} for the geometry of \(K\) and
the greedy test. We use the divisor expansion from Erd\H{o}s's
irrationality proof \cite{Lambert}. For carry constraints see Hong \cite[Lemma~4.1]{Hong},
and for separation of ordinary subsums see Kova\v{c} and Tao
\cite[Remark~4.1]{KT}.

In our earlier work \cite{Earlier} we allowed the change from \(2^n-1\)
to \(2^n-4\) at \(O(\log X/\log\log X)\) indices through \(X\) for a
given small target. In \cite{Fixed} a fixed sparse set of changes to
\(2^n-2\) works for all sufficiently late halvings of each positive
rational. Here we keep every denominator. The proof combines a
comparison at prime multiples as in \cite[Section~8, Lemma~9]{Earlier} with
the short arc argument of \cite[Section~3.1, (7) and Lemma~3]{Fixed}.
The new use of
several primes at \emph{one} binary place lets us compare three
different expansions of an arbitrary target. It does not require
periodicity of the target or of any string of digits.

\section{Leaving a gap}\label{sec:trials}

Geometric series give
\begin{equation}\label{eq:tail}
 R_n=\sum_{m\ge1}\frac{2^{-mn}}{2^m-1},\qquad
 g_n:=w_n-R_n=\sum_{m\ge2}\left(1-\frac1{2^m-1}\right)2^{-mn}.
\end{equation}
Thus \(g_n\) decreases strictly to zero. We shall use
\begin{equation}\label{eq:size}
 0<R_n-2^{-n}<4^{-n}\quad(n\ge1),\qquad
 \tfrac23\,4^{-n}<g_n<4^{-n}\quad(n\ge2).
\end{equation}
For the first bound use \(\sum_{m\ge2}w_m<1\), by comparison with
\(2^{1-m}\). For the second, the terms after \(m=2\) total less than
\(4^{-n}/3\). We also have \(2^{-n}<R_n<2^{1-n}\) for \(n\ge0\).

The set \(K\) is compact, by diagonal extraction and the tail bound.
If choices through \(h\) have sum \(s\), all their continuations lie
in \([s,s+R_h]\). These intervals for different choices through \(h\)
are disjoint, since \(w_n>R_n\) at the first disagreement. Thus each
ordinary subsum has just one selection.

To seek an \emph{infinite} selection, start a step at \(n\) with
remainder \(0<r\le R_{n-1}\). Skip \(n\) if \(r\le R_n\), and take
it if \(r>w_n\). Either choice leaves the new remainder in
\((0,R_n]\). We declare a failure when
\begin{equation}\label{eq:failure}
                R_n<r\le w_n,\qquad
                r=R_n+\alpha=w_n-\eps .
\end{equation}
The right endpoint counts as failure because taking \(n\) would
finish with a finite sum. If there is never a failure, the remainders
are positive and tend to zero, which gives an infinite selection.

\subsection{Three trials}

At a failure with \(n\ge2\) we try to add or subtract a single binary digit of the
target, or to repeat one term. We change only the unassigned part.
For example, subtract \(2^{-k}\) from the target, skip \(n\) and
take every subsequent term through \(k\). The remainder is
\[
     R_n+\alpha-2^{-k}-(R_n-R_k)=R_k-2^{-k}+\alpha.
\]
Here \(R_k-2^{-k}<4^{-k}\) and \(\alpha<4^{-n}\), so we can skip
almost to \(2n\). The question is what happens \emph{after} these
automatic skips.

For instance take \(n=8\), \(r=1027/2^{18}\) and \(k=10\).
In units of \(2^{-16}\) the target is \(256.75\). Taking \(w_8\)
costs more than \(257\), and the entire tail \(R_8\) comes to less
than \(256.34\).
Subtracting \(2^{-10}\) from the target takes away \(64\) units.
Now \(w_9+w_{10}\) leaves between \(0.436\) and \(0.437\) units.
We can skip through index 15 since \(R_{15}\) still exceeds two units.

For the general construction choose a scale \(N\ge n\) as specified
below and set
\begin{equation}\label{eq:window}
          1.22N\le k\le1.26N,\qquad T=\lfloor1.9N\rfloor .
\end{equation}
Here are the choices through \(T\) for sufficiently large \(N\).
Each entry in the four middle columns gives the number of copies
at each index in the indicated range.
\begin{center}
\begin{tabular}{@{}lccccc@{}}
\toprule
Target & \(n\) & \(n<d<k\) & \(k\) & \(k<d\le T\) & Remainder just after \(k\)\\
\midrule
\(r+2^{-k}\) & 1 & 0 & 0 & 1 & \(2^{-k}-\eps\)\\
\(r-2^{-k}\) & 0 & 1 & 1 & 0 & \(R_k-2^{-k}+\alpha\)\\
\(r\)        & 0 & 1 & 2 & 0 & \(\alpha-g_k\)\\
\bottomrule
\end{tabular}
\end{center}

For the first two rows set \(N=n\). The first remainder falls short
of \(R_k\) by \(R_k-2^{-k}+\eps\). Both this deficit and the second
remainder are positive and smaller than \(R_T\), by \eqref{eq:size}.
This accounts for the opposite choices after \(k\).

For the third row assume \(n\ge2\). The position of a repeat must depend
on how little is missing when we fill the whole tail after \(n\).
Indeed if \(\alpha\) is extremely small, placing the repeat too soon
makes \(\alpha-g_k\) negative. Choose
\begin{equation}\label{eq:scale}
 N=\lfloor\log_4(1/\alpha)\rfloor,\qquad
           4^{-N-1}<\alpha\le4^{-N}.
\end{equation}
Then \(N\ge n\), and \(0<\alpha-g_k<R_T\) as required. In all three
rows the remainder after \(T\) belongs to \((0,R_T]\). In the binary
rows even the earlier ordinary decisions are consistent with the new
target. This follows by adding the chosen terms back in reverse order,
since \(R_{d-1}=w_d+R_d\).

\begin{lemma}\label{lem:trials}
For each row, if \(N\) is sufficiently large, at least two choices
\(k\in L\) in \eqref{eq:window} allow the ordinary procedure after
\(T\) to continue without failure through \(\lfloor2N^{1+\delta}\rfloor\).
Among all integer choices in the window only \(o(N)\) fail this test.
The bounds are uniform in the remainder.
\end{lemma}

A window of this length contains many primes and squares, but only
about \(0.065\log N\) entries of \(L_*\). An exceptional set of size \(o(N)\) could contain the entire list
in that window. We will show that the exceptions are concentrated
in very few short intervals.

\subsection{What a second failure tells us}\label{sec:finite}

Fix a row. Call a trial bad if its next failure occurs at some
\(t_k\le2N^{1+\delta}\). At \(t_k\) include the rejected term and stop.
Denote this finite sequence of coefficients by \(f_k(d)\), setting it
to zero before \(n\) and after \(t_k\). Write \(\sigma=1,-1,0\) in the
order of the rows. By \eqref{eq:failure} and \eqref{eq:size},
\begin{equation}\label{eq:precision}
  0\le\sum_d f_k(d)w_d-r-\sigma2^{-k}<4^{-t_k}.
\end{equation}
The expansion is now accurate through roughly \(2t_k\) binary places,
although its coefficients end at \(t_k\). The second half of this
range reveals information about the coefficients through the earlier
terms' recurring digits,
\begin{equation}\label{eq:divisor}
          \sum_d f_k(d)w_d=\sum_{v\ge1}2^{-v}\sum_{d\mid v} f_k(d).
\end{equation}

We use two immediate facts from the table. All trials agree through
\(N\). For \(k<l\) the first disagreement of \(f_k,f_l\) has size one,
at \(k\) for a repeat and \(k+1\) for either binary change. Throughout
\(k<d<l\) the two entries are respectively zero and one, with the
order reversed for addition. At most one entry of each sequence can
exceed one, namely the repeat itself.

\section{When the second failure comes early}\label{sec:early}

We can afford to discard \(o(\log N)\) individual positions even
for \(L_*\). To keep the count below this budget take
\[
      C=\left\lfloor\tfrac1{10}\log_2\log N\right\rfloor .
\]
We first bound the number of trials with \(t_k\le CN\).
The idea, as in \cite[Section~8, Lemma~9]{Earlier}, is to follow the first
disagreement to a prime multiple. For instance at the sixth multiple,
an entry near twice the original index can reappear with multiplier
three. At the seventh multiple there is no such factorization. A complication is that a binary carry can propagate across
a long interval, as in the two expansions of \(1/2\). Recording a single
bit in each of a few well-chosen places will prevent such propagation.

\begin{lemma}\label{lem:early}
In a fixed row there are \(O(C^2 2^{2C})=o(\log N)\) bad trials with
\(t_k\le CN\).
\end{lemma}

\begin{proof}
Split the window into \(O(C)\) integer intervals \([J,J+D]\) of width
\(D\le J/(100C)\). In one interval associate to each such trial a
prime \(p\le2C\) for which
\begin{equation}\label{eq:bertrand}
           t_k+J/4\le pJ\le2t_k-J/4 .
\end{equation}
Indeed write \(t_k/J=m+\theta\), \(0\le\theta<1\). This ratio
exceeds \(1.5\), by \eqref{eq:window}. If \(\theta\le3/4\), use a
prime strictly between \(m\) and \(2m\) for \(m\ge2\), and use 2
for \(m=1\). If \(\theta>3/4\), use a prime strictly between \(m+1\)
and \(2m+2\). Bertrand's postulate \cite{Bertrand} supplies the primes,
and integrality gives the margins in \eqref{eq:bertrand}.

Let \(H_0=\lceil20\log_2 N\rceil\). The \(j\)-th multiples of possible
first disagreements lie in the interval
\[
     [a_j,b_j],\qquad a_j=jJ-(j-1)H_0,\qquad b_j=j(J+D+1).
\]
Record \(p\) and the bits \(f_k(a_j-1)\) for \(2\le j\le p\).
They lie beyond all possible repeats. Widening the intervals to the
left gives a carry \(H_0\) steps to grow after a recorded bit before
any multiple from an earlier interval can interfere. We claim that
this record determines \(k\) within the given interval.

Suppose \(k<l\) have the same record. Put \(G=f_k-f_l\) and
\[
 F(v)=\sum_{d\mid v}G(d)-\sigma(\ind_{v=k}-\ind_{v=l}),\qquad
 S=\sum_{v\ge1}2^{-v}F(v).
\]
Then \(|S|<2^{-2\min(t_k,t_l)}\) by \eqref{eq:precision}. The
integer \(c_y=\sum_{v\le y}2^{y-v}F(v)\) consequently satisfies
\begin{equation}\label{eq:carry}
  |c_y|\le 1+3(y+2)\qquad(y\le pJ+J/8).
\end{equation}
Indeed \(2^y|S|<1\) by \eqref{eq:bertrand}, and the omitted tail
after scaling is at most \(\sum_{u\ge1}2^{-u}3(y+u)\).

We show by induction for \(2\le j\le p\) that \(G\) vanishes on
\(b_{j-1}<v<a_j\). On the slightly longer interval
\[
                        b_{j-1}<v<a_j+H_0
\]
we have \(F(v)=G(v)\). To see this, a proper divisor \(d\) with
\(G(d)\ne0\) satisfies \(d\le v/2\le b_{j-1}\), so lies in an earlier
interval \([a_s,b_s]\) by induction and agreement below \(J\).
Write \(v=ud\), \(u\ge2\). If \(us<j\), then \(v\le b_{j-1}\).
Otherwise
\[
              v\ge u a_s=a_{us}+(u-1)H_0\ge a_j+H_0 .
\]
Neither is possible.

On this longer interval \(c_v=2c_{v-1}+G(v)\) with \(|G(v)|\le1\).
Once nonzero, the integer carry cannot return to zero. At \(a_j-1\)
the recorded bits agree, so a surviving carry would double to magnitude
at least two, then reach at least \(1+2^{H_0}\) by \(a_j+H_0-1\).
This contradicts \eqref{eq:carry}. Thus the carries vanish from
\(b_{j-1}\) through \(a_j-1\), proving the induction.

Let \(i\in[J,J+D+1]\) be the first disagreement. For
\(pi\le v\le pi+H_0\), both sequences have ended by
\eqref{eq:bertrand}. A contributing divisor \(d\) is below \(a_p\)
since \(d\le v/2\), so it belongs to a preceding interval \([a_s,b_s]\).
Now \(us=p\). A smaller product puts \(v\) below \(pJ\), and a larger
one puts \(v\) above \(pi+H_0\), since
\(p(D+1)+(p+1)H_0<J/8\) for large \(N\).
Primality forces \(u=p\) and \(s=1\). Thus only multiples of \(p\)
contribute, starting with \(G(i)=\pm1\) at \(pi\).

Multiply \(S\) by \(2^{pi-1}\). Earlier terms give an integer, the
term at \(pi\) gives \(\pm1/2\), and the next \(H_0\) places cost at most
\[
            \sum_{v\ge1} 2\cdot 2^{-1-pv}=\frac1{2^p-1}\le\frac13 .
\]
The rest costs \(O((pi+H_0)2^{-H_0})=o(1)\). This is impossible,
since \(2^{pi-1}S=o(1)\) by \eqref{eq:bertrand}. The record therefore
determines the trial. Counting intervals, primes and bit strings
gives the claimed bound.
\end{proof}

\section{Reading three trials at once}\label{sec:late}

Consider a later range
\begin{equation}\label{eq:later}
 X\le t_k\le 1.2X,\qquad R=X/N,\qquad C\le R\le 2N^\delta,
 \qquad \lambda=(\log R)^{-2}.
\end{equation}
Following a disagreement all the way to the \(R\)-th multiple by the
preceding argument would require far too many bits. Instead we choose
a place \(Y\) near \(1.35X\) and read the sums \eqref{eq:precision}
modulo one after multiplying by \(2^Y\). This keeps the accuracy but
erases even the added or subtracted binary digit.

\subsection{Why ten divisors of a single integer?}

Suppose three repeat trials \(k_1<k_2<k_3\) are bad in this range.
A divisor \(d\) of \(Y+4\) contributes \(f_k(d)/16\) to the reading,
by \eqref{eq:divisor}. Arrange five divisors strictly between \(k_1\)
and \(k_2\), and five more strictly between \(k_2\) and \(k_3\).
The entries on the two intervals give the following table.
\begin{center}
\begin{tabular}{@{}cccc@{}}
\toprule
Trial & \(k_1<d<k_2\) & \(k_2<d<k_3\) & Total from the ten divisors\\
\midrule
\(k_1\) & 0 & 0 & \(0\)\\
\(k_2\) & 1 & 0 & \(5/16\)\\
\(k_3\) & 1 & 1 & \(10/16\)\\
\bottomrule
\end{tabular}
\end{center}
Subtracting a binary digit gives the same table. Adding one reverses
the order of the totals. We must limit what \emph{other} divisors can
do. For \(d\mid Y+j\) call \(a=(Y+j)/d\) its multiplier. After
subtracting the common prefix, only small multipliers matter.
The multiplier 1 is absent because all three sequences have ended
before \(Y\). If for the first few \(j\) the other multipliers
apart from the ten marked ones divide \(j\) and give entries at
most one, their total contribution is at most
\begin{equation}\label{eq:beta}
 \beta=\sum_{j\ge1}2^{-j}(\tau(j)-1)
      =\sum_{a\ge2}\sum_{u\ge1}2^{-au}=R_1<0.607 ,
\end{equation}
where \(\tau(j)\) counts the positive divisors of \(j\). The last
bound follows by summing through \(a=12\) and using \(R_{12}<2^{-11}\).
Four divisors per interval would give \(0,1/4,1/2\), which fit
into half a circle. Five give three totals which cannot fit in an
arc of length \(\beta\), even allowing a little for the later \(j\).
The bound on recurring digits is the one in \cite[Section~3.1, (7)]{Fixed}.
There Lemma~3 compares readings at different positions. Here the
three trials supply the separation at one position.

Here is the precise input for getting the required divisors and
controlling the rest. We prove it in Section~\ref{sec:sieve}.
Put
\[
       H=256,\qquad \gamma=2\delta=\frac1{1000H},\qquad
       V=X^\gamma,\qquad J_0=\lceil3\log_2 X\rceil.
\]

\begin{lemma}\label{lem:sieve}
Let \(\pr\) be ten distinct primes tending to infinity, each at most
\(V\). In any interval inside \([1.3X,1.4X]\) of length at least
\(X^{0.9}\), for large \(X\) there is an integer \(Y\) such that
\begin{enumerate}[label=\textup{(\roman*)},nosep]
\item \(Y+4\equiv p\pmod{p^2}\) for every \(p\in\pr\).
\item If \(1\le j\le H\), every \(a\le V\) dividing \(Y+j\) divides
\(j\), except that when \(j=4\) it may divide \(4\prod_{p\in\pr}p\).
\item \(\displaystyle
       \sum_{H<j\le J_0}2^{-j}\#\{2\le a\le V:a\mid Y+j\}<0.001.\)
\end{enumerate}
\end{lemma}

\subsection{Locating the bad trials}

\begin{lemma}\label{lem:late}
All trial indices with a next failure in \eqref{eq:later} in the same row
can be covered by two intervals of length \(\lambda N\).
\end{lemma}

\begin{proof}
The choice of \(\lambda\) serves two purposes. Gaps of length
\(\lambda N\) leave enough primes for the construction below, and
the widths we discard are summable as \(R\) grows geometrically.

Suppose the covering fails. Starting with the smallest index and covering to the right
twice, we find three indices \(k_1<k_2<k_3\) with both gaps larger
than \(\lambda N\). Put \(Y_0=1.35X\). For each of the two gaps
choose five primes \(p\) so that \((Y_0+4)/p\) lies in its middle
third. The prime ranges are disjoint, at scale \(R\), of lengths
\(\gg R/(\log R)^2\). We use the prime number theorem in the form
\[
             \sum_{p\le u}\log p=u+o(u/\log^2 u)
\]
with the sum over primes, for instance \cite[Theorem~1]{PNT}.
This works uniformly since \(R\ge C\to\infty\).

For \(|Y-Y_0|\le0.01\lambda X\), each \((Y+4)/p\) stays in its
assigned gap, since \(p>R\). This interval has length at least
\(X^{0.9}\) for large \(N\). The primes are below \(2R<V\), so use
Lemma~\ref{lem:sieve} to choose \(Y\) in that interval.

Let \(U=\sum_{d\le N}f_k(d)w_d\), common to the three trials.
By \eqref{eq:precision} and \eqref{eq:divisor} each of
\begin{equation}\label{eq:reading}
             \sum_{j\ge1} 2^{-j}
                   \sum_{\substack{d\mid Y+j\\d>N}}f_k(d)
\end{equation}
is within \(2^{-0.6X}\) of \(2^Y(r-U)\) modulo one, since \(Y>k\)
and \(Y\le1.4X\). For \(j\le J_0\) any nonzero contribution has
\[
              2\le a=\frac{Y+j}{d}\le 2R<V.
\]
Indeed \(d\le t_k<Y\) and \(d>N\). The part after \(J_0\) is
\(O((Y+J_0)2^{-J_0})=o(1)\), even bounding the inner sum by
\(2(Y+j)\). The part from \(H<j\le J_0\) is below \(0.002\) by
Lemma~\ref{lem:sieve}(iii).

For \(j\le H\), the multipliers \(a\mid j\) give \(d\ge Y/H>1.26N\)
for large \(N\). Thus they cannot see a repeat and their total is
in \([0,\beta]\). Every other multiplier must be at \(j=4\) and
contain a chosen prime \(p\). Any additional factor gives
\(d\le(Y+4)/(2p)<N\). Hence the only ones left are precisely the ten
multipliers \(p\in\pr\). They give the displayed table.

Let \(a_i\) be the marked contribution to trial \(i\) and put
\(z=2^Y(r-U)\). All other contributions to \eqref{eq:reading}
are nonnegative. Thus for each trial
\[
       a_i+e_i\equiv z+o(1)\pmod1,\qquad
       0\le e_i\le\beta+0.002+o(1).
\]
All three \(a_i\) must lie on the \emph{same} arc running backwards
from \(z\), up to vanishing errors at the endpoints. Its length is
at most \(0.609+o(1)\). The sign matters here, since a two-sided
error bound would double the length. But \(0,5/16,10/16\) have
largest circular gap \(6/16\), so the shortest arc containing them
has length \(10/16=0.625\). This is a contradiction.
\end{proof}

\begin{proof}[Proof of Lemma~\ref{lem:trials}]
Use Lemma~\ref{lem:late} for \(X=CN(6/5)^j\), \(j\ge0\), up to
\(2N^{1+\delta}\). The intervals removed have total length at most
\[
             2N\sum_{j\ge0}\frac1{(\log C+j\log(6/5))^2}
                        =O(N/\log C)=o(N).
\]
Their number is at most
\begin{equation}\label{eq:number}
       \frac{2\delta}{\log(6/5)}\log N+O(1)<0.00003\log N
\end{equation}
eventually. Lemma~\ref{lem:early} removes only \(o(\log N)\)
additional points. This proves the assertion about all integers.

For primes the full window contains \(\gg N/\log N\) choices.
Each interval of length \(\lambda N\) in it costs
\(O(\lambda N/\log N)\) primes by the same prime number theorem,
since \(\lambda\gg1/\log^2 N\). We may extend an interval past the
window for this estimate. For perfect \(b\)-th powers the window
contains \(\gg_b N^{1/b}\) choices and an interval costs
\(O_b(1+\lambda N^{1/b})\), by taking \(b\)-th roots. In each case
the number removed is of lower order than the number available.

Finally the inverse function \((\log u)^2\) counts the entries of
\(L_*\) in the window up to bounded error. There are
\[
     2\log(1.26/1.22)\log N+O(1)>0.06\log N
\]
such entries for large \(N\). An interval of length \(\lambda N\)
contains at most \(1+O((\lambda+1/N)\log N)\), allowing for the
floor in \eqref{eq:list}. The error terms sum to \(o(\log N)\),
and \eqref{eq:number} handles the ones. Thus even on this list the
number of available choices tends to infinity.
\end{proof}

\section{Controlling the other multipliers}\label{sec:sieve}

We prove Lemma~\ref{lem:sieve}. To keep \(Y+j\) free of unwanted small
prime factors for the first 256 shifts, we can exclude the corresponding
residues at each prime. Extending this rule unchanged to \(3\log_2 X\)
shifts would be expensive. The weight \(2^{-j}\) allows us to lower
the prime cutoff as \(j\) increases. The point is to do so slowly
enough that the \emph{expected} number of surviving multipliers at
shift \(j\) grows more slowly than \(2^j\). This use of several
cutoffs follows Tao and Ter\"av\"ainen \cite[Section~1.2]{TT}.
See also our earlier sieves \cite[Section~8]{Fixed} and
\cite[Section~3]{Variation}. Here we need the estimates after forcing
ten prime divisors at a single shift.

\subsection{The progression and its exclusions}

Fix a sufficiently large constant \(B>1000H\) and put
\(W_0=\operatorname{lcm}(1,\ldots,B)^2\). Require
\begin{equation}\label{eq:crt}
        W_0\mid Y,\qquad Y\equiv-4+p\pmod{p^2}\quad(p\in\pr).
\end{equation}
Eventually every \(p\in\pr\) exceeds \(B\). By the Chinese remainder
theorem this leaves a progression of \(M\gg_B X^{0.9-20\gamma}\)
points in the given interval. In particular \(M\ge X^{0.69}\).

Group the primes \(\ell>B\) outside \(\pr\) and at most \(V\) into
blocks
\[
        z_{i+1}<\ell\le z_i,\qquad z_i=X^{\gamma 2^{-i}},
                        \qquad i=0,1,\ldots .
\]
Only \(O(1+\log\log X)\) blocks matter. For \(\ell\) in block \(i\)
exclude
\[
      Y\equiv -j\pmod\ell,\qquad
      1\le j\le\nu_\ell:=\min(H(i+1),\lfloor\ell/1000\rfloor).
\]
Each new block halves \(\log z_i\) while the number of shifts
we exclude grows at most linearly in \(i\). This keeps the sum of
the exponents in the counting argument below finite.
Write \(G\) for survival of all these exclusions. At shifts
\(1\le j\le H\), prime factors through \(B\) have exactly their
exponents in \(j\), since \(W_0\) contains a higher power of each
such prime than divides \(j\). The primes in \(\pr\) occur only at
shift 4 and there to exponent one. The remaining primes through \(V\)
are excluded. This proves (i) and (ii) on \(G\).

\subsection{Counting survivors}

First model the residues at the sieved primes as independent and
uniform. In every block
\(\sum 1/\ell\le0.70\) for \(B\) sufficiently large, since the
endpoints are a number and its square, and the reciprocal prime sum
is then \(\log 2+o(1)\) by partial summation of the prime number
theorem. For the block meeting \(B\) we may enlarge to \((B,B^2]\).
Thus the expected number of hits in block \(i\) is at most
\(0.70H(i+1)\). Since \(\nu_\ell/\ell\le0.001\), the probability
\(v_i=\prod_\ell(1-\nu_\ell/\ell)\) of no hit in that block is at
least \(e^{-H(i+1)}\). In particular \(v_*=\prod_i v_i=X^{-o(1)}\).

We give the transfer to the progression because we will also need
a uniform bound with an extra divisibility condition. Let \(Z_i\)
count hits in block \(i\), set \(m_i=10H(i+1)\), and put
\[
     U_i=\sum_{s=0}^{m_i}(-1)^s\binom{Z_i}{s},\qquad
     D_i=\binom{Z_i}{m_i}.
\]
The Bonferroni inequalities give
\(U_i-D_i\le\ind_{Z_i=0}\le U_i\). Telescoping the difference
of products and using \(U_i\ge0\) gives
\[
    \prod_i U_i-\sum_iD_i\prod_{a\ne i}U_a
           \ \le\ \ind_G\ \le\ \prod_i U_i .
\]
In the independent model the factorial moment bound gives
\[
       \E D_i\le\frac{(0.70H(i+1))^{m_i}}{m_i!}
                     \le(0.07e)^{m_i}.
\]
Thus \(\sum_i \E D_i/v_i<10^{-4}\), by the geometric series.
By independence and \(v_i\le\E U_i\le v_i+\E D_i\), both
bounds have expectations within \(0.001v_*\) of \(v_*\). These
estimates remain valid with any specified primes left out.

Upon expansion each term specifies residues at primes with product
at most
\[
              \prod_i z_i^{m_i}
               = X^{10H\gamma\sum_{i\ge0}(i+1)2^{-i}}=X^{0.04},
\]
where the infinite product is an upper bound. For each squarefree
product \(r\) the number of specifications is \(X^{o(1)}\). Indeed
\(\nu_\ell=O_H(1+\log\log X)\) and the number \(\omega(r)\) of prime
factors is \(O(\log X/\log\log X)\), by \(r\ge\omega(r)!\).
The additional sum over blocks in the lower bound costs only another
\(X^{o(1)}\). Each specification has its model frequency in the
progression up to \(1/M\), by coprimality with its step. The total
rounding error is \(O(X^{0.04+o(1)}/M)\). Consequently a uniform
point in the progression satisfies \(\Prob(G)>0.99v_*\).

\subsection{Conditioning on a multiplier}

Write \(a=a_0\prod_{p\in\pr}p^{e_p}\le V\), where \(a_0\) is coprime
to the marked primes. The condition \(a\mid Y+j\), if compatible
with \eqref{eq:crt}, forces \((a_0,W_0)\mid j\) and specifies one
residue of the progression parameter modulo
\[
           \frac{a_0}{(a_0,W_0)}\prod_{p\in\pr}p^{\max(0,e_p-2)} .
\]
Drop the sieve conditions at primes dividing \(a_0\). This can only
increase the joint count, and now each specification in the upper
bound is coprime to the extra modulus. Its main term is divided by
that modulus while the rounding error is still at most \(1/M\).
Each dropped prime increases the model survival probability by a
factor less than two. Dividing by \(\Prob(G)\) gives the uniform bound
\begin{equation}\label{eq:conditional}
 \Prob\bigl(a\mid Y+j\ \big|\ G\bigr)
 \le 2\,\frac{j}{a_0}2^{\omega(a_0)}
     \prod_{p\in\pr}p^{-\max(0,e_p-2)}+O(X^{-0.6}).
\end{equation}
Here the event on the left is divisibility, conditional on survival.

For \(j>H\) put \(i=\lceil j/H\rceil-1\). A prime \(\ell\mid a_0\)
possible on \(G\) must be at most \(1000j\) or greater than \(z_i\).
Indeed primes through \(B\) must divide \(j\), and in block \(i\)
or later the residue for \(j\) is excluded whenever \(\ell>1000j\).
The sum of reciprocals of possible primes is at most
\(\log(1000j)+0.70i\), using the earlier blocks for primes exceeding
both \(B\) and \(z_i\). Thus
\[
 \sum_{a_0}\frac{2^{\omega(a_0)}}{a_0}
    \le\prod_{\ell\ {\rm possible}}\left(1+\frac2{\ell-1}\right)
    \le e^2(1000j)^2 e^{1.4i},
\]
where we used \(\sum_{m\ge2}1/(m(m-1))=1\). Each marked prime
contributes at most \(3+1/(p-1)\le4\) on summing over its exponents.
The accumulated error in \eqref{eq:conditional} is \(O(VX^{-0.6})\)
per shift. The conditional mean of the sum in (iii) is therefore at most
\[
  4^{10}\sum_{j>256}2^{-j}\,2j e^2(1000j)^2 e^{1.4j/256}+o(1)
                       <0.001
\]
for large \(X\). For example use \(e^2<9\) and \(e^{1.4/256}<1.01\).
The first term of this upper bound is below \(10^{-50}\) and successive
ratios are below \(0.52\). Some survivor satisfies (iii), completing
the proof of Lemma~\ref{lem:sieve}.
\qed

\section{Sparse binary expansions}\label{sec:ordinary}

First consider what the two binary operations give for a fixed
target. Define
\[
 D_L(h)=\left\{\sum_i2^{-k_i}:
       h<k_1<k_2<\cdots,\quad k_i\in L,\quad
       k_{i+1}>k_i^{1+\delta}\right\},
\]
including zero and allowing finite sums. If a prescribed sequence
of choices through \(h\) has sum \(s\), denote the set of actual
continuations by \(K_s\), with \(h\) understood. For sets \(U,V\)
of reals use \(U\pm V=\{u\pm v:u\in U,\ v\in V\}\) for either sign.

\begin{corollary}\label{cor:interval}
For every sufficiently large \(h\) and every such \(s\),
\[
     [s,s+R_h]\subseteq
          \bigl(K_s+D_L(h)\bigr)\cap\bigl(K_s-D_L(h)\bigr).
\]
\end{corollary}

\begin{proof}
The left endpoint already belongs to \(K_s\). Start the ordinary
procedure on the remaining part of any other target. At every failure
use the same row throughout, either adding a binary digit each time
or subtracting one each time. Choose a successful \(k\in L\) by
Lemma~\ref{lem:trials}. The next failure, if any, occurs at
\(n'>2n^{1+\delta}>k^{1+\delta}\). Each change preserves the choices
before the failure. If this continues forever, the selected prefixes
converge to a point of \(K_s\), since each adjusted target belongs to
the corresponding interval of length \(R_T\to0\). The total change
in either direction belongs to \(D_L(h)\).
\end{proof}

\subsection{Keeping the ones coming}

A dyadic target in the preceding argument, with additions only,
might produce just finitely many extra digits. This would itself
give an infinite ordinary subsum with rational value. We need a way
to continue even in that case.

\begin{proof}[Proof of Theorem~\ref{thm:ordinary}]
Extend the prescribed choices arbitrarily to a sufficiently large
depth \(h\), still writing \(s\) for their sum. Choose a dyadic \(q\)
strictly between \(s\) and \(s+R_h\) on the mesh \(2^{-h-2}\).
Apply the addition procedure to \(q\). All inserted positions exceed
\(h+2\), so each addition writes a new one in the binary expansion.
At a failure \(n\) keep two successful alternatives from
Lemma~\ref{lem:trials}. We call these additions forced, referring
to the need for a change, even though there is a choice of position.

If the current dyadic target survives forever, its ordinary selection
omits infinitely many terms. Otherwise the target would be \(W\)
minus a finite sum, irrational by Erd\H{o}s's theorem
\cite{Lambert}. Take an arbitrarily late \(h'\) for which \(h'+1\)
is omitted. Keeping the decisions through \(h'\) leaves room above
the current target of at least \(w_{h'+1}\). Choose either of two
positions
\[
                       k\in L\cap[1.10h',1.13h']
\]
and add \(2^{-k}\). This fits in the room available. Such positions
exist for large \(h'\) by the same elementary counts and prime number
theorem used in Section~\ref{sec:late}. Resume ordinary choices at
\(h'+1\). Call this addition voluntary. We can always take \(h'\)
larger than twice the \((1+\delta)\)-th power of the last inserted
position, and larger than \(2(h+2)\).

After a forced addition the next inserted position exceeds the
\((1+\delta)\)-th power of the current one, by the trial bound or by
our choice of \(h'\). Only a voluntary addition followed by a forced
one can miss this bound. Even then the next position is at least
\(1.22h'>1.05\cdot1.13h'\). Two such shorter steps cannot be
consecutive. This proves \eqref{eq:gaps}.

Each path in the resulting binary tree fixes longer and longer
prefixes, so the limiting binary expansion gives an ordinary subsum
as in Corollary~\ref{cor:interval}. At each split all later positions
exceed \emph{both} alternatives. Thus different paths give distinct
values. This is an existence proof and requires no algorithm for
deciding whether a target survives forever.

Taking logarithms in \(k_{i+2}>k_i^{1+\delta}\) gives the count of
ones by considering the two parities separately. Also \(k_{i+1}/k_i\)
is unbounded. Truncation at \(k_i\) gives denominator \(2^{k_i}\) and
positive error at most \(2^{1-k_{i+1}}\). These nonperiodic expansions
are therefore Liouville numbers, and their ordinary selections must
be infinite.
\end{proof}

If every infinite ordinary subsum is irrational, voluntary additions
are never needed. Under that hypothesis the theorem holds with
\(k_{i+1}>k_i^{1+\delta}\) eventually.

\section{How many exponents make the sparse digits?}\label{sec:mass}

For the binary expansion of \(1/3\) in the introduction, a shift
by two places does nothing. Multiplying by \(2^2-1\) therefore
gives an integer. The same idea works locally. If two tails starting
\(\ell\) places apart agree for just four digits, their difference
has magnitude at most \(1/16\). We will find many pairs of tails
for which even this much agreement is impossible if the exponents
have too little reciprocal mass.

\subsection{Detecting a mismatch with four digits}

Fix \(\ell\ge1\), write \(q=2^\ell-1\) and set
\(F(v)=\#\{a\in A:a\mid v\}\). By the divisor expansion,
\begin{equation}\label{eq:massread}
 U(n)=q\sum_{j\ge1}2^{-j}F(n+j-1)
      \equiv 2^{n+\ell-1}S(A)-2^{n-1}S(A)\pmod1 .
\end{equation}
Modulo one this is the difference between the binary tails starting
at \(n+\ell\) and \(n\). Thus \(\dist(U(n),\Z)>1/16\) forces a
mismatch \(\xi_i\ne\xi_{i+\ell}\) at some \(n\le i\le n+3\).

Suppose the lower bound \eqref{eq:mass} fails. With \(T=\log\log X\)
and \(J=\lceil10\log T\rceil\), there is a sequence \(X\to\infty\)
along which
\begin{equation}\label{eq:smallmass}
                 R(X):=\sum_{\substack{a\in A\\a\le X}}\frac1a
                         =o(T/J).
\end{equation}
The argument of \cite[Sections~3--7]{Mass} gives a scale \(M\)
with \(T/2\le\log\log M\le T\), two sets \(P_1,P_2\) in
\((M/3,2M/3]\cap\N\), and two real numbers \(u_1,u_2\) such that
\begin{align}
    \frac1{|P_i|}\sum_{n\in P_i}|U(n)-u_i|&=o(1)\quad(i=1,2),
       \label{eq:samples}\\
                 \dist(u_1-u_2,\Z)&\ge1/4.\label{eq:separate}
\end{align}
We explain the deduction below. With the cutoffs used there,
\(|P_i|\gg_{A,\ell}M e^{-0.012T}\). With two smaller cutoffs we get
\begin{equation}\label{eq:sizeP}
                       |P_i|\ge M\exp(-o(T)).
\end{equation}

By \eqref{eq:separate}, at least one \(u_i\) has distance at least
\(1/8\) from the integers. By \eqref{eq:samples} all but
\(o(|P_i|)\) members of that sample have \(|U(n)-u_i|<1/32\).
At each of these starts we detect a mismatch. A single mismatch
can account for at most four starts, all the indices tested being
at most \(M\) for large \(M\). Thus
\[
     \#\{s\le M:\xi_s\ne\xi_{s+\ell}\}
                  \ge (1-o(1))|P_i|/4 .
\]
Already the original size estimate proves the proposition for
\(\kappa>0.024\), since \(T\le2\log\log M\). With \eqref{eq:sizeP}
the lower bound is \(M/(\log M)^{o(1)}\), contradicting the
hypothesis for every fixed \(\kappa>0\).

\subsection{Two separated readings}

Theorem~2 of \cite{Mass} assumes rationality. We need the estimates
preceding the final integer comparison in its proof. In its notation
take
\(a_d=\ind_A(d)\), \(b=2\), \(m=1\) and the fixed odd \(q\)
from \eqref{eq:massread}. The size assumptions in (3) of \cite{Mass}
hold since \(J\le10^{-6}T\) eventually and \(R(X)\le e^{J/5}\).
In (4) there one counts only exponents of the form
\[
       d=hv,\qquad 1\le h\le J^3,\qquad v>1,\qquad
                     p\mid v\ \Longrightarrow\ p>Z
                     \quad\text{for every prime }p.
\]
Write \(R_*\) for their reciprocal sum over \(A\) through \(X\).
The important freedom here is that \eqref{eq:smallmass} gives
\(R_*\le R(X)=o(T/J)\) for \emph{any} \(Z\).

Section~3.2 of \cite{Mass} uses the prime power change of Ringer
\cite[Appendix~F.11.1]{Ringer} to prescribe two lists of factors
\(d_j,d'_j\). The first entries are \(t,t/p\), where \(t\in A\)
has largest prime power divisor \(p^\alpha\) exceeding every prime
power dividing an earlier member of \(A\). Such records are unbounded
since the integers with all their prime power divisors at most \(P\)
divide \(\operatorname{lcm}(1,\ldots,P)\). Then \(F(t)-F(t/p)=1\), since among
divisors of \(t\) containing \(p^\alpha\) only \(t\) itself belongs
to \(A\). In the readings
\[
        u_1=q\sum_{j\le J}2^{-j}F(d_j),\qquad
        u_2=q\sum_{j\le J}2^{-j}F(d'_j)
\]
the first terms therefore differ by \(q/2\), a half-integer.
Choose the record sufficiently large \emph{after fixing \(q\)}.
The lists agree for \(0<j-1<p^\alpha/3\). Farther out, the
geometric weights dominate the divisor counts, so the remaining
differences contribute at most \(1/4\) in absolute value, as in the
proof of (9) of \cite{Mass}. This gives
\eqref{eq:separate}.

The two progressions of Section~4 there fix the small prime part of
\(n+j-1\) to be \(d_j\) on one and \(d'_j\) on the other
for \(j\le J\). Take the common scale \(M\) chosen there. Let \(P_i\)
consist of the survivors of the sieve in Sections~5--6 on progression
\(i\).
The modulus is at most \(e^{0.01T}\) and the survival proportion
is \(\gg e^{-0.002T}\) with the original parameters. Sections~7.1--7.2
bound the mean absolute error from extra divisors through \(J\)
and the entire remaining tail by \(o(1)\). Multiplication by the
fixed \(q\) preserves these bounds. This proves \eqref{eq:samples}
without assuming that the readings in \eqref{eq:massread} are integers.

\subsection{Keeping a larger sample}\label{sec:cutoffs}

Two steps cost a fixed power of \(\log M\) in the preceding estimate.
We fix residues at primes through \(D\), then exclude prime factors
in \((D,Z]\) from the first \(J\) positions. A large \(Z\) in
\cite{Mass} restricts the exponents contributing to \(R_*\). Here
the \emph{total} reciprocal sum is small by \eqref{eq:smallmass}, so
we can count more exponents. We reduce both losses by taking
\[
                   D=T/\log T,\qquad Z=T^7 .
\]
Choose the progressions and \(M\) afresh as in \cite{Mass}, keeping
\(H=\lceil T^2\rceil\) and \(Y=M^{1/T^5}\). We check the changes
in the estimates.

\paragraph{Progressions.}
We still have \(t+J<D\), \(J^3<D\) and \(J\le D/100\) eventually.
Thus the small factors in the first \(J\) positions are still fixed
in full. The modulus \(W_{\rm mod}\) uses one prime power
for each of the \(\pi(D)\) primes through \(D\), each power with
logarithm \(O(\log T)\). Hence
\(\log W_{\rm mod}\ll\pi(D)\log T=O(T/\log T)=o(T)\).
For \(d=hv\) counted in \(R_*\), the test at position \(j\)
requires \(h\) to divide the prescribed small part. At every eligible
position the remaining test has probability \(1/v=h/d\) in the
independent residue model. Since \(h\le J^3<D\), the choice of
residue at the marked prime in (11) of \cite{Mass} still bounds
the sum of these costs by \(O_t(JR_*)\). Hence Section~4.2 there
still gives (12)--(14) for a common \(M\).
Even the lowest cutoff \(Y^{e^{-T/4}}\) exceeds \(Z\), since its
double logarithm is at least \(T/4-5\log T\).

\paragraph{Deleting primes and counting survivors.}
For a divisor \(d\) with at most \(T\log T\) distinct prime factors,
dropping its primes from the sieve costs a factor
\(Q(d)=\prod_{p\mid d,\,p>D}(1-J/p)^{-1}\). We have
\[
   \log Q(d)\le 2J\sum_{\substack{p\mid d\\p>D}}\frac1p
       \le 2J\left(\sum_{D<p\le T(\log T)^2}\frac1p+
                           \frac1{\log T}\right)=o(J).
\]
Here the sums are over primes. The last estimate follows by partial
summation of the prime number theorem since
\(\log(T(\log T)^2)/\log D\to1\).
If \(d\) has no prime factor in \((D,Z]\), the upper bound improves
to \(2JT\log T/Z=o(1)\). This gives (16) of
\cite{Mass}. For divisors with more than \(T\log T\) distinct prime factors,
(17) there still applies because each factor is at most \(3/2\).

The first exclusions rule out prime factors in \((D,Z]\). They
cost at most
\(2J\sum_{D<p\le Z}1/p=O(J)=o(T)\) in negative log probability,
since \(\log Z/\log D\to7\). The second exclusions prevent any
of the divisors counted by \(R_*\) up to \(Y\) from occurring at the
first \(J\) positions. They cost \(O_t(JR_*)+o(1)=o(T)\) by the
preceding deletion estimates and the lift bound, as in the proof
of (18) of \cite{Mass}. Thus the
model survival probability is at least \(\exp(-o(T))\). In the
ratio of survival probabilities at two cutoffs the first exclusions
cancel, and the same bound (14) there controls the released mass.

\paragraph{Transfer and mean errors.}
The transfer in Section~6 of \cite{Mass} still has error \(O(e^{-T^2})\).
Indeed the sum of the hit probabilities up to any cutoff
\(Y^{e^{-T/4}}\le y\le Y\) is at most \(J\sum_{D<p\le y}1/p=O(JT)\).
Each progression has \(M/(3W_{\rm mod})+O(1)\) terms and the
fraction surviving is at least \(\exp(-o(T))\), giving \eqref{eq:sizeP}.

For \(d\le M^{1-e^{-T/4}}\), imposing
divisibility by \(d\) at one compatible position leaves at least
\(M/(6W_{\rm mod}d)\) terms. Since \(\log(M/d)\ge e^{T/4}\), the
logarithm of this count is at least \(\tfrac12\log(M/d)\). We can
therefore transfer at the lower cutoff \((M/d)^{1/T^5}\) as in
(20) there. Thus the conditional divisor bound is unchanged.
For larger divisors and for positions past \(H\), Section~7 of
\cite{Mass} pays a factor \(W_{\rm mod}\) divided by the survival
probability, now at most \(e^{o(T)}\). The remaining estimates use
(16), (17) and (20) of \cite{Mass} and the same endpoint bounds
with \(J(R_*+T^{-1})/T=o(1)\).
This retains \eqref{eq:samples} and completes the proof of
Proposition~\ref{prop:mass}.
\qed

\section{Repeating a term}\label{sec:repeat}

\begin{proof}[Proof of Theorem~\ref{thm:repeat}]
For \(0<x\le R_1\) omit \(w_1\) and start at \(n=2\). On failure
use the repeat row of Section~\ref{sec:trials}, with \(N\) as in
\eqref{eq:scale}. For large \(N\) choose a successful \(k\in L\).
The next failure, if present, comes at
\[
            n'>2N^{1+\delta}>(1.26N)^{1+\delta}\ge k^{1+\delta}.
\]
Its repeat must come even later.

For \(N\) below the fixed threshold use \(k=N+1\) in the repeat row
without requiring any skips after \(k\). Indeed
\(g_k<4^{-N-1}<\alpha\) and
\(\alpha-g_k<4^{-N}\le 2^{-k}<R_k\). Resume at \(k+1\).
Such repeats are bounded in position uniformly in \(x\).
For sufficiently small \(x\) the ordinary procedure skips every
index through the threshold, so there are no exceptions. At all
stages the new remainder is positive and at most the available
ordinary tail. This gives exact equality in the limit and forces
infinite support.

For larger targets a preliminary string may be necessary. At each
step take as many copies as possible, up to two, leaving a strictly
positive remainder. From \(0<r<2R_{n-1}\) this gives
\(0<r'<2R_n\). Indeed either two copies are used or
\(r'\le w_n<2R_n\). There must be an \(n\ge2\) with fewer than two
copies chosen, since after step one the remainder is strictly less
than \(2R_1\). At the first such \(n\), keep its digit. If \(r'\le R_n\)
restart the ordinary procedure at \(n+1\). Otherwise \(R_n<r'\le w_n\)
and we apply the repeat construction with \(\alpha=r'-R_n\),
taking the prescribed entries \emph{after} \(n\) only. This works
because the calculation of the remainder \(\alpha-g_k\) uses just
those entries.
\end{proof}

\subsection{How small can a common list be?}

The long delay after a repeat has a geometric consequence. Once we
specify the first repeat, all subsequent repeats together can move
the target only a tiny distance from one translate of \(K\).
To count how many translates are necessary we first find a hole
in any one of them, even inside a very short interval.

\begin{lemma}\label{lem:hole}
Every closed interval \(I\) of length \(0<s\le1\) contains a closed
interval of length \(2^{-13}s^2\) at distance at least \(2^{-13}s^2\)
from any one prescribed translate of \(K\).
\end{lemma}

\begin{proof}
Translate back to \(K\). If the middle half of \(I\) misses \(K\),
use a subinterval of the middle quarter. Otherwise take a point of
\(K\) in the middle half and keep its choices through \(h-1\), for
the least \(h\ge1\) with \(R_{h-1}<s/4\). The entire interval of
continuations lies in \(I\). Its gap at step \(h\) has length \(g_h\),
and no other prefix fills it. By minimality \(h\ge2\) and
\(s/4\le R_{h-2}<8\cdot2^{-h}\). Thus \(g_h/3>2^{-13}s^2\)
by \eqref{eq:size}. Use a subinterval of the middle third of the gap.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:sharp}]
For large \(n\) choose a whole interval of targets in the gap at
step \(n\) after \(n-1\) omissions,
\[
           I_0=R_n+[9/16,10/16]\,4^{-n},\qquad
           s_0=|I_0|=2^{-2n-4}.
\]
Every dyadic target here must use a repeat, since it exceeds \(R_n\)
but is less than \(w_n\). No index at most \(n\) can occur.
Write \(i\) for the first repeat and \(T=\lfloor n^{1+\eta}\rfloor\).
All further repeats come after \(T\). Removing the extra copies gives
\[
          x\in w_i+K+[0,R_T],\qquad x\le R_n+w_i+R_T .
\]
If \(i>2n\), then \(w_i+R_T\le(1/2+o(1))4^{-n}\), too little
to reach even the left endpoint of \(I_0\). This explains the
choice of \(9/16\). The upper endpoint stays below
\(w_n\) because \(10/16<2/3\).

There are \(k=\#(E\cap(n,2n])\) possible translates. Starting
with \(I_0\), apply Lemma~\ref{lem:hole} once for each translate,
each time keeping the resulting smaller interval. Its length after
\(j+1\) steps is \(s_{j+1}=2^{-13}s_j^2\). The final interval has
length
\[
                          s_k=2^{13-(2n+17)2^k}
\]
and is at least this far from every translate. If \(s_k>R_T\), any
dyadic rational in its interior contradicts the assumed coverage.
Hence \(s_k\le R_T<2^{1-T}\), giving
\((2n+17)2^k>T+12\). Taking logarithms gives the local bound.
Summing it over \(n=2^j\) with \(2n\le X\) gives the second bound.
\end{proof}

\section{Two infinite selections at rational distance}\label{sec:signed}

We prove Theorem~\ref{thm:signed}. There is one difficulty with
simply complementing the coefficients of Theorem~\ref{thm:repeat}.
If the ordinary procedure succeeds forever, we get no further
negative terms. In this case a long ordinary expansion of a rational
itself supplies places to introduce negative terms.

\subsection{When a change is forced}

Apply the finite preliminary part of the repetition proof to
\(W-x\) and complement its entries by \(c_d\mapsto1-c_d\).
As soon as the remaining target on that side is in \((0,R_h]\)
after \(h\) choices, our signed remainder \(r\) belongs to
\([0,R_h)\). Indeed the two remainders sum to \(R_h\). We may take
\(h\ge1\), making the first repeat if needed. Our remainder has even
reduced denominator because we have subtracted only finitely many
terms with odd denominators. Thus \(r>0\). In particular for \(x=1/2\)
we may simply start by omitting \(1\) and taking indices 2 and 3,
since \(1/2-1/3-1/7=1/42\in(0,R_3)\).

Try ordinary choices on \(r\). Just before step \(n\) the complementary
remainder is \(R_{n-1}-r\), where we update \(r\) at each step.
The two procedures make opposite choices until they both fail.
Indeed subtracting from \(R_{n-1}=w_n+R_n\) interchanges the two
outer intervals and reflects the gap into itself. Equality with
\(w_n\) is impossible by the denominator condition and equality with
\(R_n\) by irrationality of \(W\).

At a failure, use the repeat row on the complement and then
complement those coefficients back. This places exactly one negative
entry at \(k\). Apply Lemma~\ref{lem:trials} with all integers allowed.
The set \(F\) removes only \(o(N)\) choices from the window, since
\[
       \#(F\cap[1.22N,1.26N])\le 1.26N\sum_{f\in F,\ f>N}1/f.
\]
Thus at a sufficiently late failure we have at least two choices
outside \(F\), each postponing the next failure beyond \(k^{1+\delta}\).
For the finitely many earlier steps use the small-scale construction
of Section~\ref{sec:repeat}. The signed remainder after the step is
again strictly between zero and the remaining tail.

\subsection{When no further change is needed}

Suppose ordinary choices on our current rational remainder would
succeed forever. There are infinitely many ones by positivity of the
successive remainders and infinitely many zeros by irrationality of
\(W\). The exponents of the ones have divergent reciprocal sum by
\cite[Theorem~1]{Mass} applied to this rational tail.

The simplest change replaces \(0,1\) at \(d,d+1\) by \(1,-1\).
Its cost is
\[
               w_d-2w_{d+1}=\frac1{(2^d-1)(2^{d+1}-1)}.
\]
Even a single later one by place \(\lfloor3d/2\rfloor\) pays for
this. To avoid a prescribed \(F\), we want several possible positions
within a long run of ones. Let \(d\) be the zero just before a run of ones
of any length. Call a position \(i\) in the run eligible if there
is a further one, possibly in another run, at a position at most
\(\lfloor3d/2\rfloor\). Replace the entries from \(d\) through \(i\)
by a one, zeros in the interior and a minus one at \(i\). The prefix
increases by
\begin{equation}\label{eq:voluntary}
             w_d-\sum_{d<j<i}w_j-2w_i=g_d-g_i\in(0,4^{-d})
\end{equation}
for \(d\ge2\). The further one outweighs this increase. The new
remainder is positive and smaller than \(R_i\).

Eligible positions still have divergent reciprocal sum. If infinitely
many runs have length at least \(d/4\), their first \(\lfloor d/5\rfloor\)
positions are eligible for large \(d\), giving a fixed positive
contribution per run. Otherwise all sufficiently late runs have
length less than \(d/4\). Every one except possibly the last in each
such run is eligible. An ineligible last one forces the next run to
start beyond \(\lfloor3d/2\rfloor\). The corresponding \(d\)'s
therefore grow at least geometrically after discarding an initial
segment, so the omitted positions have convergent reciprocal sum.
This proves the assertion in both cases.

We may now choose either of two arbitrarily late eligible \(i\)'s
outside \(F\), both beyond the \((1+\delta)\)-th power of the preceding
negative position. Resume the ordinary procedure after the change.

\subsection{Spacing and approximation}

At every sufficiently late stage there are two possible next negative
positions. No choice introduces a negative position before the one
chosen. Hence different paths give different \(B\)'s. Each step ends
with a remainder bounded by the ordinary tail, proving equality in
the limit. As in Section~\ref{sec:ordinary}, only a voluntary change
followed by a forced change can miss the consecutive power bound.
Thus \(b_{j+2}>b_j^{1+\delta}\) eventually.

The two parity subsequences grow at least geometrically from some
point on, giving \(\sum_{i\le j}b_i=O(b_j)\) and
\(\sum_{b\in B}1/b<\infty\). There is a subsequence along which
\(b_{j+1}/b_j\to\infty\). Through \(b_j\) the partial sum for \(S(B)\)
has denominator at most \(2^{\sum_{i\le j}b_i}\), while the omitted
tail is positive and at most \(2^{2-b_{j+1}}\). This gives approximations
of arbitrarily high order. The partial sums increase strictly, so
their reduced denominators tend to infinity. The rational spacing
bound excludes rationality, and \(S(B)\) is Liouville. The same is
true of \(S(A)=x+S(B)\) by rational translation. In particular \(A\)
is infinite. Applying \cite[Theorem~1]{Mass} to the signed coefficients
\(\ind_A-\ind_B\) gives the bound \eqref{eq:mass} on \(A\cup B\).
The contribution of \(B\) is bounded. This proves
Theorem~\ref{thm:signed}.
\qed

\subsection{The first exception}

There is a precise distinction between controlling the frequency of
exceptions and postponing the first one. For instance,
\[
 \frac12\in K\quad\Longleftrightarrow\quad
 \inf\{S(B): (A,B)\text{ as in Theorem~\ref{thm:signed} for }x=1/2\}=0 .
\]
Indeed if \(1/2\in K\), its ordinary expansion must be infinite.
The first voluntary change can then be made arbitrarily late.
Conversely \(S(A)=1/2+S(B)\) and \(K\) is closed. The spacing
estimates alone leave open whether the infimum is zero.

Similarly, if a rational target in Theorem~\ref{thm:repeat} uses only
finitely many repeats, removing the extra copies leaves an infinite
ordinary subsum with rational value. We do not know whether this
happens for even one rational target. Erd\H{o}s problem~257 remains
unresolved by these constructions.

\section*{Verification}

Extract \texttt{mersenne-subsums-checks.zip} and run
\texttt{python3 checks/check.py}. Exact arithmetic
checks the example at \(n=8\), 1,150 trials with a prescribed second
failure, 46,875 signed divisor readings, 26,244 carry paths, a
ten-prime construction, finite sieve bounds, 712 nested interval
lengths and 2,025 signed changes in \eqref{eq:voluntary}. We also
check 3,603 trials at \(N=30{,}000\) with a common input within
each row, 8,160 binary blocks for shifts one through eight, and
all 6,561 signed prefixes of length eight for \(x=1\). The proofs
do not depend on the computations.

On 16 December 2026 another AI model independently reviewed the
mathematics and exposition of the 16- and 18-page drafts, reproduced
the finite checks and found no proof gap. The second review covered
the strengthened Proposition~\ref{prop:mass} for every fixed
\(\kappa>0\), including both cutoffs in Section~\ref{sec:cutoffs}.

\end{document}